\documentclass[11pt]{article}

\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The cutoff profile from alternating spins on the Ising cycle},
  pdfauthor={Yiheng Fang}
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ii}{\mathrm i}
\newcommand{\eps}{\varepsilon}
\newcommand{\tmix}{t_{\mathrm{mix}}^a}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}

\title{The cutoff profile from alternating spins on the Ising cycle}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We determine the cutoff profile of continuous-time heat-bath Glauber
dynamics on the even Ising cycle started from alternating spins. For
fixed finite inverse temperature $\beta$ with $\gamma=\tanh(2\beta)>1/3$
and $\theta=1-\gamma$, the cutoff window has order one and is centered
at $(\log n-\frac32\log\log n)/(4\theta)$. At a fixed offset $s$,
the limiting total variation and chi-squared distances are
$2\Phi(\sqrt{V_\beta(s)}/2)-1$ and $\exp(V_\beta(s))-1$, respectively,
where $V_\beta(s)=e^{4\beta-4\theta s}(2\theta/\gamma)^{3/2}/(32\sqrt\pi)$.
An exact factorization of the return probability identifies the
logarithmic correction through the quadratic vanishing of the spectral
weights at frequency zero. We show that a single statistic, the centered
energy evolved by the semigroup, has Gaussian limits under both laws.
The likelihood ratio of these two Gaussians accounts for the full
limiting second moment of the spin likelihood ratio.
\end{abstract}

\section{Introduction}

On an even cycle the alternating spin configuration is a single
Fourier mode for the evolution of the mean spin. Its amplitude decays
at rate $1+\tanh(2\beta)$. When $\tanh(2\beta)>1/3$, the expected
alternating magnetization falls below the scale of its equilibrium
fluctuations long before the chain mixes. Correlations between pairs
of spins still record the initial condition. We determine when this
information disappears and how the distance to equilibrium changes
throughout the transition.

\subsection{Model and results}
Let $n\ge 4$ be even. We index sites by $\mathbb Z/n\mathbb Z$,
using representatives $0,\ldots,n-1$. On $\{-1,1\}^n$ put
\[
 E(\sigma)=\sum_{i=0}^{n-1}\sigma_i\sigma_{i+1},\qquad
 \pi_n(\sigma)=Z_n^{-1}e^{\beta E(\sigma)},\qquad
 a_i=(-1)^i .
\]
Each site has an independent rate-one Poisson clock. When its clock
rings, the site resamples its spin from the conditional law under
$\pi_n$ given the spins at its two neighbors. Write $L$ for the
generator, $P_t=e^{tL}$ for the semigroup acting on functions, and
$\mu_t=P_t(a,\cdot)$ for the law from the alternating configuration.
Throughout, $\beta$ is fixed and finite, and we write
\[
 \gamma=\tanh(2\beta),\qquad \theta=1-\gamma,\qquad
 \rho=\tanh\beta .
\]
We assume $1/3<\gamma<1$. For a probability measure $\nu$ we write
$\nu f$ for expectation. With $D_t=d\mu_t/d\pi_n$, our conventions are
\[
 \|\mu_t-\pi_n\|_{\TV}=\tfrac12\pi_n|D_t-1|,
 \qquad
 \chi^2(\mu_t,\pi_n)=\pi_n[(D_t-1)^2].
\]
Let $\Phi$ denote the standard normal distribution function. All
logarithms are natural, and all limits in $n$ are along even integers.

\begin{theorem}\label{thm:main}
Define
\begin{equation}\label{eq:scale}
 t_n=\frac{\log n-\frac32\log\log n}{4\theta},
 \qquad
 V_\beta(s)=\frac{e^{4\beta}}{32\sqrt{\pi}}
       \left(\frac{2\theta}{\gamma}\right)^{3/2} e^{-4\theta s}.
\end{equation}
For each fixed $s\in\R$,
\begin{align}
 \lim_{n\to\infty}\|\mu_{t_n+s}-\pi_n\|_{\TV}
   &=2\Phi\left(\frac{\sqrt{V_\beta(s)}}2\right)-1,
       \label{eq:tv}\\
 \lim_{n\to\infty}\chi^2(\mu_{t_n+s},\pi_n)
   &=\exp(V_\beta(s))-1. \label{eq:chi}
\end{align}
\end{theorem}

For $0<\eta<1$, let
$\tmix(\eta)=\inf\{u\ge 0:\|\mu_u-\pi_n\|_{\TV}\le\eta\}$.

\begin{corollary}\label{cor:mix}
For every fixed $0<\eta<1$,
\begin{equation}\label{eq:quantile}
 \tmix(\eta)=t_n+
 \frac{1}{4\theta}\log\left(
 \frac{V_\beta(0)}{4[\Phi^{-1}((1+\eta)/2)]^2}\right)+o(1).
\end{equation}
Thus the alternating start exhibits cutoff with an order-one window
and displacement $-3\log\log n/(8\theta)$ from $(\log n)/(4\theta)$.
\end{corollary}

\subsection{Earlier work}
Lubetzky and Sly \cite[Theorem~1(i)]{LubetzkySly} located the mixing
time from alternating spins, in the range considered here, at
\[
 \frac{\log n}{4\theta}+O_{\beta,\eta}(\log\log n).
\]
They identified a change at $\gamma=1/3$ in the observable that
detects the initial condition, with the energy providing a lower
bound on the mixing time for $\gamma>1/3$. Caddeo and Lubetzky
\cite[Corollary~1.2]{CaddeoLubetzky} proved that on even cycles the
alternating configuration is optimal to first order among deterministic
starts at every fixed positive noise level. Their result concerns
the noisy voter model, whose binary version on the cycle gives the
heat-bath dynamics considered here. Theorem~\ref{thm:main} resolves
the correction within the earlier $O(\log\log n)$ error and gives the
two distance profiles. In a different geometry, Karageorgiou and
Prodromidis \cite{KarageorgiouProdromidis} determined the
high-temperature Curie--Weiss profile and raised the question of
profiles for other underlying graphs.

Our analysis uses two classical descriptions of the one-dimensional
dynamics introduced by Glauber \cite{Glauber}. Felderhof
\cite{Felderhof} solved the master equation for the Ising chain by
spectral methods. Mayer and Sollich \cite{MayerSollich} treated the
hierarchy of multispin correlations. We use the spectral description
to compute a single diagonal transition probability and the two-spin
equations to identify a statistic that attains the limiting total
variation distance.

\subsection{Mechanism and proof outline}
The conditional mean of a resampled spin at $i$ is
$\gamma(\sigma_{i-1}+\sigma_{i+1})/2$. Consequently the alternating
magnetization $M_a(\sigma)=\sum_i a_i\sigma_i$ satisfies
$LM_a=-(1+\gamma)M_a$. Its equilibrium mean is zero by spin-flip
symmetry. Each flip changes $M_a$ by two in absolute value, and each
flip rate $q_i$ lies between $\theta/2$ and $(1+\gamma)/2$. Applying
stationarity to $L(M_a^2)=2M_aLM_a+4\sum_i q_i$ therefore gives
\[
 \frac{n\theta}{1+\gamma}\le \pi_n M_a^2\le n .
\]
The mean $\mu_t M_a=ne^{-(1+\gamma)t}$ reaches the scale $\sqrt n$
at $(\log n)/(2(1+\gamma))$. Since $1+\gamma>2\theta$, this precedes
$t_n$ by a time of order $\log n$. The same inequality will suppress
the contribution of the odd spin-flip sector to the likelihood-ratio
second moment.

Reversibility expresses $\pi_n D_t^2$ as $P_{2t}(a,a)/\pi_n(a)$.
In Section~\ref{sec:return} we factor the return probability in the
two eigenspaces of global spin flip. In the dominant sector, the
logarithm of the normalized contribution is a sum of $\log(1+d_t(k))$
over a grid of spacing $2\pi/n$. For $k$ of order $t^{-1/2}$,
\[
 d_t(k)\sim \tfrac14 e^{4\beta} k^2
             \exp(-4\theta t-2\gamma tk^2).
\]
There are of order $n/\sqrt t$ frequencies on this scale, each carrying
an extra factor of order $1/t$ from the squared overlap. Their sum
is of order $ne^{-4\theta t}t^{-3/2}$. This accounts for the
coefficient of $\log\log n$ in \eqref{eq:scale}.
Section~\ref{sec:asymptotics} evaluates the sum, including the
contribution near the singular endpoint $k=\pi$.

To recover total variation, consider the statistic
\begin{equation}\label{eq:statistic}
 X_t(\sigma)=-\tfrac14\big[P_t(E-\pi_n E)\big](\sigma).
\end{equation}
It is a deterministic function of the observed configuration. The
semigroup averages the centered energy over separations between spins,
as made explicit in \eqref{eq:walk}. The choice of the factor $-1/4$
makes the mean shift and the equilibrium variance agree in the limit.
In fact, Section~\ref{sec:moments} shows that their spectral sums
differ from $\sum_k d_t(k)$ only by weights tending to one at zero.
Section~\ref{sec:clt} proves Gaussian limits with a common variance
by coupling local functions of the two spin fields. Finally, in
Section~\ref{sec:comparison} we use the exact second moment to show
that the Gaussian comparison captures all the limiting total variation.

\section{The return probability from alternating spins}\label{sec:return}

For $\tau\in\{+1,-1\}$, let
\[
 K_\tau=\{k\in(0,\pi):e^{\ii nk}=-\tau\},\qquad
 \eps(k)=1-\gamma\cos k .
\]
The weight of a frequency $k\in K_\tau$ at time $t$ will be
\[
 d_t(k)=e^{4\beta}\tan^2(k/2)e^{-4t\eps(k)} .
\]
We use the subscripts $+$ and $-$ for the two choices of $\tau$.

\begin{proposition}\label{prop:product}
For every $t\ge 0$,
\begin{equation}\label{eq:product}
\begin{aligned}
 \pi_n D_t^2
  &=\prod_{k\in K_+}(1+d_t(k))\\
  &\quad +n e^{2\beta}\frac{1+\rho^n}{1-\rho^n}\,
    e^{-2t(1+\gamma)}\prod_{k\in K_-}(1+d_t(k)).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Write $\sigma^i$ for $\sigma$ with spin $i$ reversed. The conditional
mean at a clock ring gives the flip rates and generator
\begin{align*}
 q_i(\sigma)&=\tfrac12-\tfrac{\gamma}{4}
   \sigma_i(\sigma_{i-1}+\sigma_{i+1}),\\
 Lf(\sigma)&=\sum_i q_i(\sigma)\big(f(\sigma^i)-f(\sigma)\big).
\end{align*}
Under $\pi_n$, conditional on the other spins, the old and resampled
values at $i$ are independent with the same law. This gives detailed
balance, whence
\begin{equation}\label{eq:return}
 \pi_n D_t^2=\sum_\sigma\frac{P_t(a,\sigma)^2}{\pi_n(\sigma)}
 =\frac{\sum_\sigma P_t(a,\sigma)P_t(\sigma,a)}{\pi_n(a)}
 =\frac{P_{2t}(a,a)}{\pi_n(a)}.
\end{equation}
Set $\Pi=\diag(\pi_n)$ and $H=-\Pi^{1/2}L\Pi^{-1/2}$. The matrix $H$
is real symmetric with diagonal $\sum_i q_i(\sigma)$ and entries
$-\sqrt{q_i(\sigma)q_i(\sigma^i)}$ on flip edges. The diagonal of
$e^{-uH}$ agrees with that of $P_u$.

\medskip
\noindent\emph{Bond variables and global spin flip.}
Record the sign of $\sigma_0$ and the bits
\[
 x_j=\tfrac12(1+\sigma_j\sigma_{j+1}),\qquad 0\le j<n.
\]
Thus $a$ corresponds to the empty string with positive sign.
The product of the $2x_j-1$ is one, so $N=\sum_jx_j$ is even since
$n$ is even. Conversely, for any such string and either initial sign,
the recursion $\sigma_{j+1}=(2x_j-1)\sigma_j$ closes up on the cycle
and recovers the configuration uniquely.

In the orthonormal configuration basis, global spin flip exchanges
$|x,+1\rangle$ and $|x,-1\rangle$ and commutes with $H$. Its
eigenspace with eigenvalue $\tau$ has basis
\[
 |x;\tau\rangle=2^{-1/2}\big(|x,+1\rangle+\tau|x,-1\rangle\big),
 \qquad N\ \text{even}.
\]
A flip at $i$ toggles $x_{i-1},x_i$. Only a flip at zero changes the
sign coordinate, multiplying the corresponding off-diagonal entry
in this basis by $\tau$. The rates for pairs $00$, $11$ and mixed
pairs are $(1+\gamma)/2$, $(1-\gamma)/2$ and $1/2$, respectively.
Hence the diagonal is $n(1+\gamma)/2-\gamma N$. Before the boundary
multiplier, the entries for $00\leftrightarrow11$ and
$01\leftrightarrow10$ are $-\delta/2$ and $-1/2$, where
$\delta=\sqrt{1-\gamma^2}$.

\medskip
\noindent\emph{Operator representation.}
On the enlarged space with basis all bit strings, let $c_j^\dagger$
insert a one at an empty site $j$ with sign
$(-1)^{\sum_{\ell<j}x_\ell}$ and give zero at an occupied site. Its
adjoint $c_j$ removes a one with the same sign. Writing
$\{A,B\}=AB+BA$, we have
\[
 \{c_j,c_\ell^\dagger\}=\ind_{\{j=\ell\}}I,\qquad
 \{c_j,c_\ell\}=\{c_j^\dagger,c_\ell^\dagger\}=0 .
\]
For distinct sites, the operation at the smaller index changes the
sign at the larger. At a single site, the two orders of insertion
and removal give complementary projections, and repeating either
operation gives zero.

With $c_n=-\tau c_0$ and $c_n^\dagger=-\tau c_0^\dagger$, the matrix
in sector $\tau$ is the restriction to even strings of
\begin{equation}\label{eq:sector}
\begin{aligned}
 H_\tau
 &=\frac{n(1+\gamma)}2 I-\gamma\sum_{j=0}^{n-1}c_j^\dagger c_j\\
 &\quad-\frac12\sum_{j=0}^{n-1}
 \big[c_j^\dagger c_{j+1}+c_{j+1}^\dagger c_j
  +\delta(c_j^\dagger c_{j+1}^\dagger+c_{j+1}c_j)\big].
\end{aligned}
\end{equation}
Indeed, on an interior bond the two signs cancel for each nonzero
transition. Across the boundary, $c_{n-1}^\dagger c_0^\dagger$ and
$c_0^\dagger c_{n-1}$ act, when nonzero, with signs $(-1)^{N+1}$
and $(-1)^{N-1}$, respectively. Both signs are negative on even
strings, as are the corresponding signs for the reverse transitions.
The factor $-\tau$ therefore gives precisely the required multiplier.

\medskip
\noindent\emph{Fourier decomposition.}
Take all $n$ momenta modulo $2\pi$ satisfying $e^{\ii nk}=-\tau$ and
make the unitary change of variables
\[
 c_j=\frac{(-1)^j}{\sqrt n}\sum_k e^{\ii kj}b_k.
\]
The factor $(-1)^j$ preserves the boundary convention because $n$ is
even. Orthogonality of the Fourier columns gives the same
anticommutation relations for the $b_k$. They annihilate the empty
string $\Omega$. Ordered products of distinct $b_k^\dagger$ applied
to $\Omega$ form an orthonormal basis. In fact, commuting removals
past insertions in an inner product gives zero unless the sets of
momenta agree, and one when they agree. There are $2^n$ such sets.

Summing the phases over $j$ selects equal momenta in the first two
sums below and opposite momenta in the third. We obtain
\begin{align*}
 \sum_j c_j^\dagger c_j&=\sum_k b_k^\dagger b_k,\\
 \sum_j(c_j^\dagger c_{j+1}+c_{j+1}^\dagger c_j)
   &=-2\sum_k\cos k\, b_k^\dagger b_k,\\
 \sum_j c_j^\dagger c_{j+1}^\dagger
   &=-\sum_k e^{\ii k} b_k^\dagger b_{-k}^\dagger
     =-2\ii\sum_{k\in K_\tau}\sin k\,b_k^\dagger b_{-k}^\dagger .
\end{align*}
Put $A(k)=\cos k-\gamma$. Apart from the constant in
\eqref{eq:sector}, each pair $k,-k$ contributes
\[
 A(k)(b_k^\dagger b_k+b_{-k}^\dagger b_{-k})
 +\ii\delta\sin k\,(b_k^\dagger b_{-k}^\dagger-b_{-k}b_k).
\]
The only unpaired momenta are $0,\pi$, present when $\tau=-1$.
Their terms $A(k)b_k^\dagger b_k$ vanish when these modes are empty.

For the diagonal entry at $\Omega$ it suffices to work on the span
of states obtained by inserting complete pairs. These states have
even parity, this span is invariant, and the unpaired modes remain
empty. Order the two members of each pair consecutively with $k>0$
first. Pair insertions and removals pass other pairs with positive
sign, so the pair terms act on separate two-dimensional factors.
In the empty and doubly occupied basis the matrix for one factor is
\[
 B_k=\begin{pmatrix}
 0&-\ii\delta\sin k\\
 \ii\delta\sin k&2A(k)
 \end{pmatrix}.
\]
Since $A(k)^2+\delta^2\sin^2 k=(1-\gamma\cos k)^2$, the eigenvalues
are $A(k)\pm\eps(k)$. The upper left entry of $B_k$ is zero, so the
squared projection of the empty vector onto the lower eigenspace is
\begin{equation}\label{eq:overlap}
 w(k)=\frac{\eps(k)+A(k)}{2\eps(k)}
     =\frac{(1-\gamma)(1+\cos k)}{2\eps(k)},\qquad
 \frac{1-w(k)}{w(k)}=e^{4\beta}\tan^2(k/2).
\end{equation}
Here $(1+\gamma)/(1-\gamma)=e^{4\beta}$. Each grid is symmetric
under $k\mapsto\pi-k$, and $|K_+|=n/2$, $|K_-|=n/2-1$. Thus
$A(k)-\eps(k)=(1+\gamma)(\cos k-1)$ gives
\[
 \frac{n(1+\gamma)}2+\sum_{k\in K_\tau}(A(k)-\eps(k))
 =(1+\gamma)\ind_{\{\tau=-1\}}.
\]
Factoring the term of the lower eigenvalue out of each diagonal
matrix element now yields, with $W_\tau=\prod_{k\in K_\tau}w(k)$,
\begin{equation}\label{eq:vacuum}
 \langle\Omega,e^{-2tH_\tau}\Omega\rangle
 =e^{-2t(1+\gamma)\ind_{\{\tau=-1\}}} W_\tau
     \prod_{k\in K_\tau}(1+d_t(k)).
\end{equation}

\medskip
\noindent\emph{Normalization.}
Using $\gamma=2\rho/(1+\rho^2)$ in \eqref{eq:overlap} gives
\[
 w(k)=\frac{(1-\rho)^2\cos^2(k/2)}{|1-\rho e^{\ii k}|^2}.
\]
Pairing conjugate roots of $z^n+1$ and $z^n-1$ gives
\[
 \prod_{k\in K_+}|1-\rho e^{\ii k}|^2=1+\rho^n,\qquad
 \prod_{k\in K_-}|1-\rho e^{\ii k}|^2=\frac{1-\rho^n}{1-\rho^2}.
\]
The denominator in the second expression removes the roots $1,-1$.
Likewise,
\[
 \prod_{k\in K_+}\cos^2(k/2)=2^{1-n},\qquad
 \prod_{k\in K_-}\cos^2(k/2)=n2^{1-n}.
\]
Indeed, at $z=-1$ each conjugate pair contributes $4\cos^2(k/2)$.
The value of $z^n+1$ there is $2$. For $z^n-1$, removing the root
$-1$ gives the derivative of magnitude $n$, and removing $1$ divides
this by two. It follows that
\begin{equation}\label{eq:normalization}
 W_+=\frac{2^{1-n}(1-\rho)^n}{1+\rho^n}=2\pi_n(a),\qquad
 \frac{W_-}{W_+}=n e^{2\beta}\frac{1+\rho^n}{1-\rho^n}.
\end{equation}
For the equality with $2\pi_n(a)$, expand each edge weight as
$\cosh\beta(1+\rho\sigma_i\sigma_{i+1})$. Only the empty and full
edge sets survive summation over spins, so
$Z_n=(2\cosh\beta)^n(1+\rho^n)$, while $E(a)=-n$.

The configuration vector of $a$ is the normalized sum of the empty
vectors in the two sectors. Hence $P_{2t}(a,a)$ is half the sum
of \eqref{eq:vacuum} over $\tau$. Equations \eqref{eq:return} and
\eqref{eq:normalization} give \eqref{eq:product}.
\end{proof}

\section{Concentration of the spectral weights}\label{sec:asymptotics}

For the rest of the paper, in asymptotic statements we fix $s\in\R$
and use $t=t_n+s$ and $V=V_\beta(s)$. Constants in estimates may
depend on $\beta$ and $s$.

\begin{lemma}\label{lem:weights}
For either $\tau$ and every continuous $g:[0,\pi]\to\R$,
\begin{equation}\label{eq:weights}
 \sum_{k\in K_\tau}g(k)d_t(k)\longrightarrow g(0)V,
 \qquad
 \max_{k\in K_\tau}d_t(k)\longrightarrow 0 .
\end{equation}
Consequently $\pi_n D_t^2\to e^V$.
\end{lemma}

\begin{proof}
The weight $\tan^2(k/2)$ has a pole at $\pi$. Since
$\eps(\pi)=1+\gamma>2\theta$, we can choose $h\in(0,\pi)$ and
$b>2\theta$ with $\eps(k)\ge b$ for $\pi-h\le k\le\pi$.
The distances of the grid points from $\pi$ are distinct positive
integer multiples of $\pi/n$. As $\tan(k/2)\le 2/(\pi-k)$,
\[
 \sum_{\substack{k\in K_\tau\\ k\ge\pi-h}}d_t(k)
 \le Cn^2 e^{-4tb}\sum_{j\ge 1}j^{-2}
 =O\big(n^{2-b/\theta}(\log n)^{3b/(2\theta)}\big)=o(1).
\]
On the complementary interval the tangent is bounded, so the maximum
there is $O(e^{-4\theta t})=o(1)$. This proves the second limit
and bounds the contribution near $\pi$ to the first.

Set $x_k=\sqrt t\,k$ and $\Delta=2\pi\sqrt t/n$. The remaining sum is
\begin{equation}\label{eq:mesh}
 \frac{e^{4\beta}n e^{-4\theta t}}{2\pi t^{3/2}}
 \sum_{\substack{k\in K_\tau\\ k<\pi-h}}
 \Delta\, g(k)t\tan^2(k/2)e^{-4\gamma t(1-\cos k)}.
\end{equation}
On compact intervals of $x_k$, the expression multiplying $\Delta$
inside the sum converges uniformly to
$g(0)x_k^2 e^{-2\gamma x_k^2}/4$. For all the terms of this sum
its absolute value is at most $C x_k^2 e^{-c x_k^2}$ for some $c>0$,
since $\tan(k/2)/k$ is bounded on $(0,\pi-h)$ and
$1-\cos k\ge 2k^2/\pi^2$. The bound decreases for large $x_k$, so
the tails are bounded by its integral starting one mesh earlier.
Both grids, with first points $\Delta/2$ and $\Delta$ respectively,
therefore give the same limit for the sum in \eqref{eq:mesh},
\[
 \frac{g(0)}4\int_0^\infty x^2 e^{-2\gamma x^2}\,dx
   =\frac{g(0)\sqrt\pi}{16(2\gamma)^{3/2}} .
\]
Since $n e^{-4\theta t}/t^{3/2}\to(4\theta)^{3/2}e^{-4\theta s}$,
multiplication by the prefactor gives $g(0)V$.

Finally, on either grid,
\[
 0\le \sum_k\big(d_t(k)-\log(1+d_t(k))\big)
 \le \tfrac12\max_k d_t(k)\sum_k d_t(k)=o(1).
\]
Both products in Proposition~\ref{prop:product} converge to $e^V$. The coefficient
of the second is $O(ne^{-2t(1+\gamma)})=o(1)$ by the strict inequality
$1+\gamma>2\theta$. This proves the second moment assertion.
\end{proof}

\section{The energy statistic and the two-spin equations}\label{sec:moments}

Let $X=X_t$ be as in \eqref{eq:statistic}. To see how its mean and
variance are related to the return probability, set
\[
 C_r=\pi_n(\sigma_0\sigma_r),\qquad
 T_r(\sigma)=\sum_{i=0}^{n-1}(\sigma_i\sigma_{i+r}-C_r),
 \qquad 0\le r\le n .
\]
Then $T_0=T_n=0$, $T_{n-r}=T_r$, and $X=-P_tT_1/4$.

\begin{proposition}\label{prop:moments}
For every $t\ge 0$, with $w$ given by \eqref{eq:overlap},
\begin{equation}\label{eq:moments}
 \pi_n X=0,\qquad
 \mu_t X=\sum_{k\in K_+}w(k)d_t(k),\qquad
 \pi_n X^2=\sum_{k\in K_+}w(k)^2d_t(k).
\end{equation}
At $t=t_n+s$, both sums tend to $V$.
\end{proposition}

\begin{proof}
For $1\le r<n$, clocks at the two endpoints of a product
$\sigma_i\sigma_{i+r}$ each contribute minus the product plus
$\gamma/2$ times the sum of the two products obtained by moving
that endpoint by one step. If endpoints coincide after a move the
product is one. Taking stationary expectations and summing the
centered equations over $i$ gives
\begin{align}
 2C_r&=\gamma(C_{r-1}+C_{r+1}),\qquad C_0=C_n=1,
       \label{eq:equilibrium}\\
 LT_r&=-2T_r+\gamma(T_{r-1}+T_{r+1}),\qquad T_0=T_n=0.
       \label{eq:two}
\end{align}

For $k\in K_+$ define $F_k=\sum_{r=1}^{n-1}\sin(kr)T_r$. The sine
vectors with $k=m\pi/n$, $1\le m<n$, are orthogonal with squared
norm $n/2$, by summing products over a full period of length $2n$
and pairing $r$ with $2n-r$. For even $m$ the vectors are
antisymmetric under $r\mapsto n-r$ and have zero coefficient in the
expansion of $(T_r)$. Thus \eqref{eq:two} and sine inversion give
\begin{equation}\label{eq:sine}
 LF_k=-2\eps(k)F_k,\qquad
 T_1=\frac2n\sum_{k\in K_+}\sin k\, F_k .
\end{equation}
The eigenvalues are distinct, so reversibility gives orthogonality
of the $F_k$ in $L^2(\pi_n)$.

Multiply \eqref{eq:equilibrium} by $\sin(kr)$ and sum over the
interior indices. The two boundary coefficients are both $\sin k$,
giving
\[
 \sum_{r=1}^{n-1} C_r\sin(kr)=\frac{\gamma\sin k}{\eps(k)} .
\]
On the other hand,
$\sum_{r=1}^{n-1}(-1)^r\sin(kr)=-\tan(k/2)$ by taking imaginary
parts in $\sum_{r=0}^{n-1}(-e^{\ii k})^r=2/(1+e^{\ii k})$. Hence
\begin{equation}\label{eq:initial}
 F_k(a)=-n\left(\tan(k/2)+\frac{\gamma\sin k}{\eps(k)}\right)
       =-\frac{n(1+\gamma)\tan(k/2)}{\eps(k)} .
\end{equation}

The norm of $F_k$ can be obtained from the same boundary computation.
Consider the uncentered observable
$U_k=\sum_{r=1}^{n-1}\sin(kr)\sum_i\sigma_i\sigma_{i+r}$.
It is independent of $\beta$ and $F_k=U_k-\pi_n U_k$. Differentiating
the finite Gibbs average therefore gives
\begin{align*}
 \pi_n(F_kT_1)
 &=\Cov_{\pi_n}(U_k,E)
   =\partial_\beta(\pi_n U_k)\\
 &=n\partial_\beta\left(\frac{\gamma\sin k}{\eps(k)}\right)
   =\frac{2n(1-\gamma^2)\sin k}{\eps(k)^2}.
\end{align*}
By \eqref{eq:sine} the left side equals $(2/n)\sin k\,\pi_n F_k^2$.
Consequently
\begin{equation}\label{eq:mode}
 v_k:=\pi_n F_k^2=\frac{n^2(1-\gamma^2)}{\eps(k)^2},
 \qquad
 m_k:=\mu_t F_k=e^{-2t\eps(k)}F_k(a).
\end{equation}
Equations \eqref{eq:initial} and \eqref{eq:mode} identify the weight
in the return probability as $d_t(k)=m_k^2/v_k$. Moreover,
\begin{equation}\label{eq:projection}
 X=-\frac1{2n}\sum_{k\in K_+}\sin k\, e^{-2t\eps(k)}F_k
   =\sum_{k\in K_+} w(k)\frac{m_k}{v_k}F_k,
\end{equation}
where the second equality uses \eqref{eq:overlap}. Taking expectations
and using orthogonality proves \eqref{eq:moments}. Since $w$ extends
continuously to $[0,\pi]$ with $w(0)=1$, applying \eqref{eq:weights}
to $w$ and $w^2$ gives both limits.
\end{proof}

The coefficients $m_k/v_k$ have a direct probabilistic interpretation.
They are the coefficients of the orthogonal projection of $D_t-1$
onto the span of the $F_k$, since $\pi_n[(D_t-1)F_k]=m_k$.
By \eqref{eq:projection} the squared $L^2(\pi_n)$ distance from $X$
to this projection is
\[
 \sum_{k\in K_+}(1-w(k))^2 d_t(k)=o(1).
\]
Thus evolving the energy produces the projection to leading order
and, as we show next, also gives a convenient spatial representation.

\section{Gaussian fluctuations under the two laws}\label{sec:clt}

\begin{proposition}\label{prop:clt}
For $t=t_n+s$, the laws of $X=X_t$ satisfy
\[
 X\xrightarrow[\pi_n]{\mathrm{law}}\mathcal N(0,V),
 \qquad
 X\xrightarrow[\mu_t]{\mathrm{law}}\mathcal N(V,V).
\]
Here the second parameter denotes variance.
\end{proposition}

The exact moment calculation supplies the equilibrium variance.
To transfer it to $\mu_t$ we first approximate $X$ under each law by
a sum of bounded variables with a finite range of dependence. We
then couple the two sums locally. The small probability of a discrepancy
in a fixed neighborhood suffices for comparing covariances, even though
the two global means differ by order one.

\begin{proof}
Put $R=\lceil(\log n)^2\rceil$. For large $n$ we have $t<R$ and
$10R<n$. In this proof we call a sequence negligible if it is
$o(n^{-A})$ for every fixed $A>0$.

\medskip
\noindent\emph{Truncating the separations.}
Let $p_t(u,r)$ be the transition kernel of a walk on
$\{1,\ldots,n-1\}$ jumping at rate $\gamma$ in each direction and
killed on hitting $0$ or $n$. The kernel has row sums at most one.
Its generator has diagonal $-2\gamma$ and adjacent entries $\gamma$.
The system \eqref{eq:two} for $(P_t T_r)_{1\le r<n}$ has precisely
this generator with an extra diagonal term $-2\theta I$. Solving
the finite system gives
\begin{equation}\label{eq:walk}
 P_tT_1=e^{-2\theta t}\sum_{r=1}^{n-1}p_t(1,r)T_r .
\end{equation}
Define
\[
 f_i(\sigma)=-\tfrac14 e^{-2\theta t}
       \sum_{r=1}^R p_t(1,r)(\sigma_i\sigma_{i+r}-C_r),
 \qquad B=\tfrac12 e^{-2\theta t}.
\]
Then $|f_i|\le B=O(n^{-1/2}(\log n)^{3/4})$. Reaching $r>R$
requires at least $R$ jumps, so
\begin{align}
 \left\|X-\sum_i f_i\right\|_\infty
 &\le nB\,\Prob\{\mathrm{Pois}(2\gamma t)\ge R\}\notag\\
 &\le nB\exp\big(2\gamma t(e-1)-R\big). \label{eq:space}
\end{align}
This bound is negligible.

\medskip
\noindent\emph{Truncating the spin histories.}
On $[-R,0]$ take independent rate-one Poisson processes at the sites.
At each event, independently, write a fresh fair spin with probability
$\theta$, and otherwise copy a uniformly chosen neighbor. This is the
binary noisy voter representation. Its conditional mean is
$\gamma(\sigma_{i-1}+\sigma_{i+1})/2$, which specifies the required
binary law. Use the same marked processes to construct two samples
at time zero. For $\sigma^\pi$, start from an independent $\pi_n$
sample at time $-R$. For $\sigma^\mu$, start from $a$ at time $-t$.
Their marginal laws are $\pi_n$ and $\mu_t$.

To read a spin, trace its history backwards. A fresh spin determines
the answer, while a copy sends the path to the indicated neighbor.
A path reaching the initial time reads the spin there. Along a single
path, the successive waiting times until the time horizon are
rate-one exponentials with independent marks. Indeed, the superposed
process read backwards has rate $n$ with independent uniform site
labels. Until the next event at the current site these labels thin
the process by a factor $1/n$. At that event the unused sequence
is independent with its original law, even if the path returns to
a previously visited site.

It follows that the probability of seeing no fresh spin in a time
interval of length $u$ along the path is $e^{-\theta u}$. The
probability of making $R$ copies before the first fresh spin within
any given horizon is at most $\gamma^R$. In particular, for each $j$,
\begin{equation}\label{eq:coupling}
 \Prob\{\sigma_j^\pi\ne\sigma_j^\mu\}\le e^{-\theta t},
\end{equation}
since a fresh spin on the common path after time $-t$ fixes both
values. Paths from different sites may coalesce. We use only
single-path bounds and union bounds.

For both samples stop a path at its $R$th copy and assign $+1$ if
this occurs. In the stationary construction also assign $+1$ if
the path reaches $-R$ without a fresh spin. In the construction from
$a$ retain the deterministic starting value if the path reaches
$-t$ before stopping. Denote the truncated fields by
$\widehat\sigma^\pi,\widehat\sigma^\mu$. For $\nu\in\{\pi,\mu\}$,
\[
 \Prob\{\widehat\sigma^\nu\ne\sigma^\nu\}
 \le n(\gamma^R+e^{-\theta R}).
\]
This is negligible. Each truncated spin depends only on the marked
site processes within cyclic distance $R$, since any initial value
still used is deterministic. Put
\[
 Y_i^\nu=f_i(\widehat\sigma^\nu),\qquad S^\nu=\sum_i Y_i^\nu .
\]
By \eqref{eq:space} and the bound $2nB$ on the change of the sum
on the discrepancy event,
\begin{equation}\label{eq:approx}
 \|S^\nu-X(\sigma^\nu)\|_2\ \text{is negligible}.
\end{equation}
The norm here is under the common construction. Each $Y_i^\nu$ is
measurable with respect to the marked processes on the cyclic interval
$[i-R,i+2R]$. Put $m=3R$. If the minimum cyclic distance between
any two of several index sets exceeds $m$, the corresponding families
of variables are independent because they use disjoint sets of processes.

\medskip
\noindent\emph{Comparison of variances.}
For each $i$, \eqref{eq:coupling} and the single-site truncation
bounds give
\[
 \Prob\{Y_i^\pi\ne Y_i^\mu\}
 \le q_n:=(R+1)(e^{-\theta t}+2\gamma^R+2e^{-\theta R}).
\]
Indeed, $f_i$ uses at most $R+1$ spins. Hence the two means differ
by at most $2Bq_n$. The products $Y_i^\pi Y_j^\pi$ and
$Y_i^\mu Y_j^\mu$ differ with probability at most $2q_n$, so their
expectations differ by at most $4B^2q_n$. The same bound holds for
the difference of the products of the means by changing one factor
at a time. Both covariances vanish at distances greater than $m$.
Summing gives
\begin{equation}\label{eq:variance}
 |\Var S^\pi-\Var S^\mu|\le 8n(2m+1)B^2 q_n=o(1),
\end{equation}
since $nB^2=O((\log n)^{3/2})$ and
$e^{-\theta t}=O(n^{-1/4}(\log n)^{3/8})$. By
Proposition~\ref{prop:moments} and \eqref{eq:approx},
$\Var S^\pi\to V$. Equation~\eqref{eq:variance} then gives
$\Var S^\mu\to V$ as well.

\medskip
\noindent\emph{Independent blocks.}
For either sample set $Z_i=Y_i^\nu-\E Y_i^\nu$. Then $|Z_i|\le 2B$,
and for any set of sites $I$ the covariance sum satisfies
\[
 \Var\left(\sum_{i\in I} Z_i\right)\le 4B^2|I|(2m+1).
\]
Take $\ell=\lfloor n^{1/4}\rfloor$ and $J=\lfloor n/(\ell+m)\rfloor$.
Starting from zero, retain the first $\ell$ sites in each of $J$
successive intervals of length $\ell+m$, discarding the last $m$
sites in each interval and the entire remainder. The final gap
separates the last retained block from the first around the cycle.
The retained block sums $U_1,\ldots,U_J$ of the $Z_i$ are therefore
independent. The variance of the discarded sum is at most
\[
 4B^2(2m+1)\big(nm/\ell+\ell+m\big)=o(1).
\]
The triangle inequality in $L^2$ now gives
$v_n:=\sum_j\E U_j^2\to V$, and
$\max_j|U_j|\le 2B\ell=:b_n\to0$.

For a direct normal approximation, take independent centered normal
variables $G_j$ of matching variances, independent of the blocks.
For each fixed $u\in\R$ replace the blocks one at a time in the
characteristic function of their sum. Taylor expansion of
$x\mapsto e^{\ii ux}$ at the sum of the other terms gives cancellation
through order two by independence and matching moments. With
$G\sim\mathcal N(0,1)$, the absolute difference of the characteristic
functions is bounded by
\[
 \frac{|u|^3}{6}\sum_j\big(\E|U_j|^3+\E|G_j|^3\big)
 \le \frac{|u|^3}{6}\big(1+\E|G|^3\big)b_n v_n=o(1),
\]
since every block standard deviation is at most $b_n$. The normal
sum has characteristic function $e^{-u^2v_n/2}$, so the retained
sum converges in law to $\mathcal N(0,V)$. Restoring the discarded
centered terms and applying \eqref{eq:approx} changes the sum by
$o(1)$ in $L^2$ after centering. Adding the means from
Proposition~\ref{prop:moments} proves the assertion.
\end{proof}

\section{From the second moment to total variation}\label{sec:comparison}

The two Gaussian limits already give a lower bound on total variation
by testing whether $X>V/2$. For the reverse bound we use the equality
of the limiting second moments of the spin and Gaussian likelihood
ratios. Truncation lets us use weak convergence without an exponential
moment estimate for $X$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since $\chi^2(\mu_t,\pi_n)=\pi_n D_t^2-1$, Lemma~\ref{lem:weights}
proves \eqref{eq:chi}. Let $Z\sim\mathcal N(0,V)$ and set
\[
 h(x)=e^{x-V/2},\qquad h_M(x)=\min\{h(x),M\},\quad M>0 .
\]
The function $h$ is the density of $\mathcal N(V,V)$ relative to
$\mathcal N(0,V)$ and satisfies $\E h(Z)^2=e^V$. For fixed $M$,
both $h_M$ and $h_M^2$ are bounded continuous functions. By
Lemma~\ref{lem:weights} and Proposition~\ref{prop:clt},
\begin{align}
 \pi_n[(D_t-h_M(X))^2]
 &=\pi_n D_t^2-2\mu_t h_M(X)+\pi_n[h_M(X)^2]\notag\\
 &\longrightarrow e^V-2\E[h(Z)h_M(Z)]+\E[h_M(Z)^2]\notag\\
 &=\E[(h(Z)-h_M(Z))^2]. \label{eq:truncate}
\end{align}
The limit in \eqref{eq:truncate} tends to zero as $M\to\infty$ by
dominated convergence. For every $M$, Cauchy--Schwarz gives
\[
 \left|\pi_n\big[|D_t-1|\big]-\pi_n\big[|h_M(X)-1|\big]\right|
 \le \big(\pi_n[(D_t-h_M(X))^2]\big)^{1/2}.
\]
The truncated absolute moment on the left converges to
$\E|h_M(Z)-1|$. Taking $n\to\infty$ first in this comparison and
then $M\to\infty$ gives
\[
 \lim_{n\to\infty}\|\mu_t-\pi_n\|_{\TV}=\tfrac12\E|h(Z)-1|.
\]
Now $\E h(Z)=1$, and $h(x)>1$ exactly when $x>V/2$. It follows that
\begin{align*}
 \tfrac12\E|h(Z)-1|
  &=\E\big[(h(Z)-1)\ind_{\{Z>V/2\}}\big]\\
  &=\Prob\{Z+V>V/2\}-\Prob\{Z>V/2\}\\
  &=2\Phi(\sqrt V/2)-1 .
\end{align*}
This proves \eqref{eq:tv}. In particular, Proposition~\ref{prop:clt}
shows that the events $\{X_t>V/2\}$ attain the limiting distance.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mix}]
The function $p(s)=2\Phi(\sqrt{V_\beta(s)}/2)-1$ is continuous and
strictly decreasing from one to zero. Solving $p(s_\eta)=\eta$ gives
\[
 s_\eta=\frac{1}{4\theta}\log\left(
       \frac{V_\beta(0)}{4[\Phi^{-1}((1+\eta)/2)]^2}\right).
\]
For every fixed $u>0$, Theorem~\ref{thm:main} places the distance at
$t_n+s_\eta-u$ strictly above $\eta$ and that at $t_n+s_\eta+u$
strictly below $\eta$ for all sufficiently large $n$. Applying a
Markov kernel contracts total variation and leaves $\pi_n$ invariant
when the kernel is $P_v$ for $v\ge 0$. Thus the distance is
nonincreasing in time and
\[
 t_n+s_\eta-u\le \tmix(\eta)\le t_n+s_\eta+u .
\]
Letting $u\downarrow0$ proves \eqref{eq:quantile}. For any two fixed
levels $0<\eta_1<\eta_2<1$ the mixing times have ratio tending to
one and difference tending to $s_{\eta_1}-s_{\eta_2}\in(0,\infty)$.
This establishes the claimed cutoff and window.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}